\documentclass[11pt,leqno]{amsart}
\usepackage[a4paper,hmargin=26mm,vmargin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,esint,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={The Neumann problem for the stationary Stokes system on convex cones and convex domains},
 pdfauthor={Martin Dindoš},pdfkeywords={Stokes system, Neumann problem, convex domains, operator pencil}}
\allowdisplaybreaks[1]
\usepackage{needspace}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\av}{\fint}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\gs}{\nabla_S}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\N}{\mathcal N}
\newcommand{\Lip}{\operatorname{Lip}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\sk}{\operatorname{skew}}
\newcommand{\Kc}{\mathcal K}
\newcommand{\Yc}{\mathcal Y}
\newcommand{\Jc}{\mathcal J}

\newcommand{\Gc}{\mathcal G}
\newcommand{\HH}{\mathcal H}

\newcommand{\sph}{\partial\Sigma}
\newcommand{\sym}{\operatorname{sym}}
\newtheorem{maintheorem}{Theorem}

\title[The Neumann problem for Stokes on convex domains]
{The Neumann problem for the stationary Stokes system on
convex cones and convex domains}
\author{Martin Dindo\v{s}}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
We consider the Neumann problem for the stationary Stokes system
on bounded convex domains in $\R^n$. For the conormal derivative
$\partial_\nu u-\pi\nu$ we obtain solvability for $1<p\le82.30171$
in every dimension $n\ge3$. In dimensions three and four the upper
bounds can be replaced by $113.43613$ and $84.3848$, respectively.
We also characterise the upper endpoint on a given convex domain
in terms of homogeneous solutions on cones obtained by dilating
the domain about boundary points. A cone with $n-j$ directions of
translation contributes the exponent $(j-1)/(1-\re\lambda)$.
The proof uses a second derivative identity on convex cones and
a count of the balls on which the boundary is close to a cone
with a given number of directions of translation.
\end{abstract}
\maketitle

\section{Introduction and main results}
In \cite[Theorem C(i)]{V} we proved that on every bounded convex
domain $\Omega\subset\R^n$, $n\ge3$, the $L^p$ Neumann problem
for the stationary Stokes system with conormal derivative
$\partial_\nu u-\pi\nu$ is solvable for
\[
             1<p<(4+2\sqrt2)\frac{n-1}{n-2}.
\]
In particular, one can take $p_0=4+2\sqrt2$ in the interval
$(1,p_0)$ common to all dimensions.\medskip

In this technical paper we address a single question.
\emph{How much further can we push the upper endpoint of the
Neumann solvability range using known techniques?}
With the help of AI we combine second derivative estimates on
convex domains with the analysis of homogeneous solutions on
cones and optimise the resulting inequalities. We obtain
$p_0>82.30171$, with larger bounds in dimensions three and four.\medskip

More precisely, we consider the problem
\begin{equation}\label{pde}
 \begin{cases}
 -\Delta u+\nabla\pi=0,\quad\dv u=0 &\text{in }\Omega,\\
 \partial_\nu u-\pi\nu=g &\text{on }\partial\Omega ,
 \end{cases}
\end{equation}
where $\nu$ denotes the outward unit normal. We write
$S=\nabla u-\pi I$, $(\nabla u)_{ij}=\partial_j u_i$, and call
$S\nu$ the traction throughout. The choice of the conormal
derivative matters. Replacing $\nabla u$ by $\nabla u+(\nabla u)^t$
changes the problem.

We say that $(N)_p$ is solvable if for each $g\in
L^p(\partial\Omega,\R^n)$ of integral zero there is a solution
with nontangential boundary values as in \eqref{pde} and
\begin{equation}\label{goal}
 \|N(\nabla u)\|_{L^p(\partial\Omega)}
       +\|N\pi\|_{L^p(\partial\Omega)}
       \le C_{\Omega,p}\|g\|_{L^p(\partial\Omega)} .
\end{equation}
We require uniqueness in this class, modulo a constant velocity.
Here $N$ is the nontangential maximal function with a fixed
sufficiently large aperture. The pressure is fixed by the data.

\begin{maintheorem}\label{main}
On every bounded convex domain in $\R^n$, the Neumann problem
\eqref{pde} is solvable with estimate \eqref{goal} for
\[
 1<p\le b(n),\qquad
 b(n)=\begin{cases}
 113.43613 & n=3,\\
 84.3848 & n=4,\\
 82.30171 & n\ge5 .
 \end{cases}
\]
In each case the upper bound can be increased by a positive
absolute constant.
\end{maintheorem}

For the Laplacian, Geng and Shen \cite{L} proved solvability of the
Neumann problem for every $1<p<\infty$ on bounded convex domains.
For \eqref{pde} they obtained the full range in dimension two
and, for $n\ge3$, the ranges \cite[Theorem 1.1]{GS}
\[
  1<p<4+\eps\quad(n=3),\qquad
  \frac{2(n-1)}{n+1}-\eps<p<\frac{2(n-1)}{n-2}+\eps\quad(n\ge4).
\]
Miao and Peng \cite[Theorem 1.2]{MP} obtained the explicit upper
bounds $16/3$ for $n=3$ and
$(2(n-1)+2(n+1)/(n(n-1)))/(n-2)$ for $n\ge4$.

The numbers in Theorem~\ref{main} are lower bounds for the
optimal upper endpoints. We do not know whether any of the latter
is finite. The next result gives an exact formulation of the
remaining question on cones.

\subsection{Which cones determine the range?}
A cone $C$ will be an open convex cone with vertex zero, nonempty
interior and $0\in\partial C$. It can be written as the epigraph
of a convex positively homogeneous Lipschitz function in suitable
coordinates. Indeed one can take any interior direction as the
vertical direction. Write
\[
 L(C)=\overline C\cap(-\overline C),\qquad j(C)=n-\dim L(C).
\]
Thus $L(C)$ is the space of translations preserving $C$.
The cone is pointed if $L(C)=\{0\}$.

Let $\mathcal C(\Omega)$ denote all cones which are limits of
$(\Omega-Q_i)/r_i$ with $Q_i\in\partial\Omega$ and $r_i\downarrow0$.
We use local uniform convergence of the defining graphs in a
boundary chart. The centres may move. Of the possible limits
we retain those invariant under all dilations about zero.

On $C$ consider a nonzero solution of the form
\begin{equation}\label{mode}
 u=r^\lambda U(\omega),\qquad \pi=r^{\lambda-1}P(\omega),
 \qquad r=|X|,\quad\omega=X/r ,
\end{equation}
of finite local energy up to the vertex and with zero traction
on the wall. That is, $u\in H^1(C\cap B_R)^n$, $\pi\in L^2(C\cap B_R)$
for every $R$, $\dv u=0$ and $\int_C S:\nabla V=0$ for every
smooth compactly supported ambient test $V$. We call $\lambda$
a degree of $C$. Substitution of \eqref{mode} in the equation
gives the Neumann operator pencil on $C\cap\Sph^{n-1}$, see
\cite[Section 9]{V}. The degrees are its eigenvalues in the
energy range. We allow complex degrees and complex solutions.

Put
\begin{equation}\label{individual}
 P_\Omega=\inf\left\{\frac{j(C)-1}{1-\re\lambda}:
 C\in\mathcal C(\Omega),\ \lambda\text{ a degree of }C,\
                  0<\re\lambda<1\right\},
\end{equation}
where the infimum of the empty set is infinity.

\begin{maintheorem}\label{criterion}
Let $\Omega$ be as in Theorem~\ref{main}. For $1<p<\infty$,
$(N)_p$ is solvable on $\Omega$ if and only if $p<P_\Omega$.
If $P_\Omega$ is finite, the infimum in \eqref{individual}
is attained.
\end{maintheorem}

One consequence is that $(N)_p$ is solvable for all finite
$p>1$ if at each boundary point the supporting normals span
a space of dimension at most two. In Section~\ref{cap} we give
a sufficient condition involving only the first positive scalar
Neumann eigenvalue on the spherical sections. In dimension three
this gives every finite $p>1$ on a rectangular box.

To see the reason for the numerator in \eqref{individual},
suppose first that $\Omega$ agrees near zero with a product
$C_j\times\R^{n-j}$ where $C_j$ is pointed in $\R^j$.
A mode of degree $\lambda$ on $C_j$ extends to the product
independently of the last $n-j$ variables. The integral of
the $p$-th power of its radial derivative on the wall contains
the factor
\[
                  \int_0^1 r^{j-2-p(1-\re\lambda)}\,dr .
\]
Theorem~\ref{criterion} shows that this test continues to give
the exact range when the cones occur only as limits. In particular
one need not assume any rate of convergence to a cone.

\begin{cor}\label{universal}
For $j\ge3$ let $a_j$ be the infimum of $1$ and the real parts
in $(0,1)$ of all degrees of pointed convex cones in $\R^j$.
The largest $P(n)$ for which $(N)_p$ is solvable for every
$1<p<P(n)$ on every bounded convex domain in $\R^n$ is given by
\begin{equation}\label{critical}
       P(n)=\min_{3\le j\le n}\frac{j-1}{1-a_j}.
\end{equation}
In particular the optimal dimension independent upper endpoint
is $p_*=\inf_{j\ge3}(j-1)/(1-a_j)$, with $1/0=\infty$.
If $p_*<\infty$, the infimum over $j$ is a minimum.
\end{cor}

In particular $p_*>82.30171$. Corollary~\ref{universal}
concerns an open interval. Attainment in Theorem~\ref{criterion}
uses a fixed Lipschitz character and does not settle attainment
when one varies the domain.

\subsection*{Comments on the proofs and Acknowledgements}
There are two parts to the proof. First we estimate the degree
in \eqref{mode}. We apply the convex boundary identity to each
row of the stress and then to a tangential field obtained by
taking the radial component of the velocity gradient. The two
identities involve the same part of the Hessian. We keep the pairing of this
term with the tangential gradient until the two identities
are combined. A square with a complex coefficient then allows
us to treat the real and nonreal degrees together. The last step is a finite polynomial inequality.
We give the rational parameters and the verification in the
appendix. There is also a limitation to this calculation. In
dimension five its scalar inequalities alone cannot raise the
bound to $82.30172$.

The second part concerns the passage to a Lipschitz graph.
An estimate using the worst decay at every point of the boundary
loses the factor $j-1$. We count separately the balls on which
the graph is close to a cone with $n-j$ translation directions.
We then stop at scales where the graph can be approximated by
its tangent plane. For the converse we use the Dirichlet estimate
on the original domain to obtain a local estimate which passes
to every limiting cone.

We use \cite{V} for the range $1<p\le2$, the estimates at two,
the Dirichlet estimate on convex domains and the inversion of the
pencil on a fixed cone. The proof of the upper range in the present
paper is independent of the weighted estimate in \cite[Section 13]{V}.

\medskip\noindent\emph{Acknowledgements.}
This paper was written with heavy AI assistance. We also used AI
to help develop the proofs, optimise the parameters and write the
code for the exact arithmetic checks in Appendix~\ref{app}.

\section{The radial identity on a convex cone}\label{radialpart}
In the next three sections $n$ denotes the dimension of the cone.
We shall apply the result also with $n$ replaced by a smaller
transverse dimension $j$.

\begin{theorem}\label{numeric}
Let $C$ be a convex cone in $\R^n$, $n\ge3$. Every degree
$\lambda$ with $0<t=\re\lambda<1$ satisfies
\begin{equation}\label{targets}
 \frac{n-1}{1-t}>
 \begin{cases}
 113.43613 & n=3,\\
 84.3848 & n=4,\\
 82.30171 & n=5,\\
 85.94 & n=6,\\
 85 & n=7,\\
 82.32 & 8\le n\le35,\\
 2(n+\sqrt n) & n\ge36 .
 \end{cases}
\end{equation}
For each fixed $n$ these bounds hold also for the infimum
over the cones and degrees in question.
\end{theorem}

Let $\Sigma=C\cap\Sph^{n-1}$, $A=\nabla u$ and $H=\nabla^2u$.
We work with a solution \eqref{mode} in the indicated strip.
By \cite[Lemma 9.2]{V}, $A$ and $\pi$ belong locally to $H^1$
up to the wall, including the vertex. In particular we may use the
trace of $S$ on the wall and the first angular derivatives of $A$
and $P$ on the link. We use normalised surface
measure on $\Sigma$ and inner products linear in the first
entry. Fields on the link are evaluated at radius one. Write
\[
 \begin{gathered}
 d=n-1,\quad \lambda=t+i\tau,\quad \rho=1-\lambda,\quad
 a=d+\lambda,\quad \xi=a-2,\quad \ell=d+t,\\
 \gamma=1-t,\quad z=\tau^2,\quad b=|\rho|^2,\quad
 D=n-2+2t,\quad k=D-2 .
 \end{gathered}
\]
In the radial and tangential frame put
\[
 A=\begin{pmatrix}Z&G^t\\W&B\end{pmatrix},\qquad
 B_s=(B-B^t)/2,\qquad H_P=\gs P .
\]
Thus $G\cdot\nu=0$, $B\nu=P\nu$ and $\tr B=-Z$.
Use covariant derivatives on tangential indices, with
$(\gs G)_{ab}=\nabla_b G_a$. We set
\[
 \begin{gathered}
 g=\|G\|^2,\quad y=\|Z\|^2,\quad x=\|A\omega\|^2,\quad
 E=\|A\|^2,\quad e=E/D,\quad q=te-x,\\
 p=\|P\|^2,\quad h=\|H_P\|^2,\quad
 \sigma=\|B_s\|^2,\qquad R=aZ+\rho P .
 \end{gathered}
\]
In Sections~\ref{radialpart}--\ref{certificate} the letter
$p$ denotes the squared pressure norm. We use $\E$ for the mean
on the link. We shall see below that $R=-\dv_S G$.
The symbol $\nu$ on the link is the outward conormal of
$\sph$ in the sphere. The energy identity on the truncated
cone gives
\begin{equation}\label{q}
 e=\lambda\|U\|^2-\ip P{U\cdot\omega},\qquad
 Q:=\ip P Z=x-\bar\lambda e=-q+i\tau e .
\end{equation}
Indeed, use the velocity times a radial cutoff as test and
then multiply the first equation by $\bar\lambda$, recalling
that $A\omega=\lambda U$. The radial integral of the square
of $H$ has exponent $k-1$ at zero. Since $u$ is nonaffine,
local square integrability gives $k>0$.

\subsection{The inequality on a rough convex domain}
For use at edges of the cone we give the approximation argument.
On a bounded convex open set $O$, a field $v\in L^2$ with divergence
and curl in $L^2$ and vanishing weak normal trace belongs to $H^1$
and satisfies
\begin{equation}\label{gaffney}
 \int_O|\nabla v|^2\le
 \int_O\left(|\dv v|^2+\sum_{i<j}|\partial_i v_j-\partial_j v_i|^2\right).
\end{equation}
For a smooth tangent field on a smooth convex domain the
difference between the right and left sides is the integral
of the second fundamental form on the field. This follows by
integrating $\dv((v\cdot\nabla)v-v\,\dv v)$, for real and
imaginary parts separately. This is the identity used in the
scalar and Stokes arguments of \cite{M,L,GS}.

Here is a proof of the passage to the indicated weak class.
Approximate $v$ by smooth ambient $v_i$ in the three $L^2$ norms
of $v,\dv v,\operatorname{curl}v$ on $O$, first by contracting the
argument about an interior point and then by mollification.
For each fixed $v_i$ choose a smooth convex approximation $O_i$
of $O$ sufficiently close that the pullbacks of all three
fields to $O$ still converge strongly to their respective
limits. Use radial maps $\Phi_i:O\to O_i$ about the interior
point. They are uniformly bi-Lipschitz with $\Phi_i\to I$
uniformly and $D\Phi_i\to I$ a.e. This follows by taking
reciprocals of the convex gauges on the sphere and using
the supporting plane inequality at differentiability points
of the limit. The domains have a common inner and outer ball.

Correct the normal component on $O_i$ by solving
\[
 \int_{O_i}(\nabla f_i\cdot\nabla w+f_i w)
        =\int_{O_i}(v_i\cdot\nabla w+(\dv v_i)w)
\]
for real fields, and similarly for the imaginary parts. After
pullback the right hand sides tend to zero in the dual of $H^1(O)$.
Indeed the two coefficients of $\nabla w,w$ converge strongly
in $L^2$, and the limiting functional is the weak normal trace.
Hence $\|f_i\|_{H^1(O_i)}\to0$. The smooth fields
$v_i-\nabla f_i$ are tangent, their curls are unchanged and
their divergences are $\dv v_i-f_i$. Apply \eqref{gaffney}
on $O_i$ and pass to the limit by weak lower semicontinuity.
For the last step the pullbacks are bounded in $H^1(O)$ and
the physical gradients pulled back converge weakly to $\nabla v$,
by convergence of the maps and their differentials. This proves
\eqref{gaffney}.

\subsection{The curvature on the link}
For $H^1$ tangent fields $X,V$ on $\Sigma$ with vanishing
normal trace at $\sph$, put
\[
 \Gamma(X,V)=\ip{\dv_S X}{\dv_S V}
      -\ip{\gs X}{(\gs V)^t}-(d-1)\ip X V,\qquad
 \Gamma(X)=\Gamma(X,X).
\]
This is a nonnegative Hermitian form. Indeed apply
\eqref{gaffney} to $\zeta(r)X(\omega)$ on a truncated cone,
where $\zeta$ is real and supported away from zero and the cap.
In the radial frame the derivative has blocks
\[
  \begin{pmatrix}0&-\zeta X^t/r\\
                  \zeta' X&\zeta\gs X/r\end{pmatrix}.
\]
Integrating $2\zeta\zeta' r^{n-2}$ by parts gives
$\Gamma(X)\ge0$.
For a smooth link it is the integral of the polarised second
fundamental form, divided by $|\Sigma|$. All calculations below
use the volume definition. We write
\[
       D_0V=\sym\gs V-\frac{\dv_S V}{d}I .
\]
In particular
\begin{equation}\label{norm}
 \|D_0 V\|^2+\Gamma(V)
  =c_0\|\dv_S V\|^2-(d-1)\|V\|^2+\|\sk\gs V\|^2,
                     \qquad c_0=\frac{d-1}d .
\end{equation}

This follows by splitting the derivative into its symmetric and
skew parts. We record a consequence which will also be used for
the pressure.
\begin{lemma}\label{poincare}
For $f\in L^2(\Sigma)$ of mean zero the mean zero solution of
$-\Delta_S w=f$, $\partial_\nu w=0$, belongs to $H^2(\Sigma)$.
Moreover, writing $v'=v-\E v$, we have
$\|\gs v\|^2\ge d\|v'\|^2$ for every $v\in H^1(\Sigma)$.
\end{lemma}
\begin{proof}
Extend $w$ to be homogeneous of degree zero on an annulus.
Multiply its Euclidean gradient by a radial cutoff away from
the ends. The field has divergence and curl in $L^2$ and zero
normal trace on a truncated convex cone. Hence \eqref{gaffney}
gives the first assertion. Apply \eqref{norm} to $\gs w$ for
a first nonconstant Neumann eigenfunction $w$ with eigenvalue
$\mu$. We get $c_0\mu^2\ge(d-1)\mu$, as required.
\end{proof}

\subsection{The rows of the stress}
We keep the contribution of the curvature in
\eqref{gaffney}. Write each row of $S$ at radius one as $s_i\omega+V_i$
with $V_i$ tangent to the sphere. Then $V_i\cdot\nu=0$ on
$\sph$ and $\sum_i\omega_i V_i=G$.

\begin{lemma}\label{retain}
On every convex link we have
\begin{align}
 &k\big((2t-1)E-Dx-2\gamma p\big)
           -\|H\|^2-\|\nabla\pi\|^2\nonumber\\
 &\hspace{15mm}=\sum_i\Gamma(V_i)
   =\Gamma(G)+\sum_i\Gamma(V_i-\omega_i G)\ge\Gamma(G).
 \label{split}
\end{align}
\end{lemma}
\begin{proof}
First consider
a single row $v=f(r)(s(\omega)\omega+V(\omega))$ with a smooth
radial factor supported in an annulus and $V\cdot\nu=0$.
Its Euclidean derivative has blocks
\[
 \begin{pmatrix}
 f's&(f/r)(\gs s-V)^t\\
 f'V&(f/r)(\gs V+sI)
 \end{pmatrix}.
\]
In the integral of $|\dv v|^2-
\sum_{ij}\partial_i v_j\overline{\partial_j v_i}$ use
$\ip{\gs s}V=-\ip s{\dv_S V}$ and
\[
 \int_0^\infty 2\re(f'\bar f)r^{n-2}\,dr
     =-(d-1)\int_0^\infty |f|^2r^{n-3}\,dr .
\]
All terms involving $s$ cancel. The result is
$|\Sigma|\Gamma(V)\int_0^\infty |f|^2 r^{n-3}\,dr$.
Take $f(r)=\zeta(r)r^{\lambda-1}$, with $\zeta$ real,
and sum over the rows. Alternatively expand the same integral
using $\dv S=0$. The terms quadratic in $\nabla\zeta$ cancel
and one obtains
\[
 -\int_C\zeta^2(|H|^2+|\nabla\pi|^2)
 -2\int_C\zeta\nabla\zeta\cdot
       \big(\tfrac12\nabla |A|^2-\re\dv(\pi\bar S)\big).
\]
The mean radial component of the flux at radius one is
$(2t-1)E-Dx-2\gamma p$. Indeed the first term contributes
$-\gamma E$. For the second, apply the divergence theorem
to $(\pi\bar S)^t X$ with a radial cutoff. The wall term vanishes
and homogeneity gives
\[
 \E[\omega\cdot\dv(\pi\bar S)]
  =D\,\E[\omega\cdot\pi\bar S\omega]-\E[\tr(\pi\bar S)]
  =D Q+(n-D)p .
\]
Now use \eqref{q}.
Integration by parts in $r$ in the second integral gives the
factor $k$ after division by
$|\Sigma|\int_0^\infty\zeta^2r^{k-1}\,dr$.
This proves the first equality.

For a smooth scalar $\varphi$ on the sphere one has
\[
             \Gamma(\varphi X,Y)=\Gamma(X,\bar\varphi Y).
\]
In fact the difference is the mean of $\nabla_i\varphi$
times $\nabla_j(X_i\bar Y_j-X_j\bar Y_i)$. Integration by
parts gives zero since the tensor is skew and has zero
normal trace. This calculation holds in $W^{1,1}$ by the
product rule and the $L^2$ trace of $H^1$ fields. Expanding
the sum of squares in \eqref{split} and using
$\sum_i\omega_i^2=1$ now proves the second equality.
\end{proof}

In particular $t>1/2$ and $0\le y\le x\le t e$.
Since $\partial_r A=-\rho A$ at radius one,
$b E\le k(2t-1)E$. Counting both the radial row and the
radial column in each component of the Hessian gives
$b(2E-x)\le k((2t-1)E-Dx)$. As $b<kD$ and $x>0$, this yields
\begin{equation}\label{box}
           \tfrac12<t<1,\qquad 0\le z\le(n-2)/2 .
\end{equation}

\section{The angular identities and the mixed term}
For the Laplacian there is no pressure term in \eqref{q} and
\eqref{split} immediately rules out $0<t<1$. For the Stokes
system the difficulty is that $\re Q$ may be negative. We first
explain what can be obtained by the scalar Poincar\'e inequality
alone.

\subsection{The derivatives in a moving frame}
At a point on the sphere take a geodesic orthonormal frame
$e_1,\ldots,e_d$ and put
\[
 M_{ab}=\omega\cdot H(e_a,e_b),\qquad
 J_{cab}=e_c\cdot H(e_a,e_b),\qquad v=\|W\|^2=x-y .
\]
Thus $M$ is symmetric and $E=x+g+\|B\|^2$. A subscript zero
on a matrix denotes its trace free part. The following relations use both the equation and homogeneity.
We use the convention $(\gs G)_{ab}=\nabla_b G_a$.
\begin{align}
 \gs Z&=\lambda G+W,&
 \gs G&=B^t+M-ZI,\label{grad}\\
 \dv_S G&=-a Z-\rho P,&
 \dv_S B&=\gs P-G-(a-1)W,\label{div}\\
 \tr M&=-\rho(P-Z),&
 (B-P I)\nu&=0\quad\text{on }\partial\Sigma.\label{trace}
\end{align}
For example, since $A$ has degree $\lambda-1$,
$H(\omega,e_b)=-\rho A e_b$ and $H(\omega,\omega)=-\rho A\omega$.
Also $\nabla_b^{\R^n}e_a=-\delta_{ab}\omega$ at the point.
Differentiating $G_a=\omega\cdot A e_a$ gives the transpose
in \eqref{grad}. Taking the tangential trace of $H$ gives
$\nabla\pi+\rho A\omega$, whose radial component is $\tr M$. For the
row divergence of $B$ the two frame derivatives contribute
$-G-dW$. The remaining term is $\gs P+\rho W$. This proves
\eqref{grad}--\eqref{trace}.

Integrating $\dv_S G$ yields $a\E Z=-\rho\E P$. Introduce
\[
       p_0=\frac{|\E P|^2}{|a|^2},\qquad
       p_1=\|P-\E P\|^2,\qquad p=(\ell^2+z)p_0+p_1 .
\]
The two mixed products we need are determined by the scalar
norms. Integration of \eqref{div} against $Z$ and $P$ gives
\begin{align}
 \ip G W&=a y+\rho Q-\bar\lambda g=C_0+i\tau C_1,\label{GW}\\
 \ip G{\gs P}&=a\bar Q+\rho p=N_0+i\tau N_1 .\label{Gh}
\end{align}
Using \eqref{q} the four real coefficients are
\begin{equation}\label{coeff}
 \begin{aligned}
 C_0&=\ell y-\gamma q+z e-tg,& C_1&=y+q+\gamma e+g,\\
 N_0&=\gamma p-\ell q+z e,& N_1&=-p-q-\ell e .
 \end{aligned}
\end{equation}
These formulas also define $C_1,N_1$ when $\tau=0$.

\begin{lemma}\label{large}
For every mode in Theorem~\ref{numeric},
\[
  2t-1\ge\frac1{\sqrt{1+Dk/d}}>\frac1{\sqrt n}.
\]
\end{lemma}
\begin{proof}
Put $X=\sqrt x$, $w=\sqrt{h/d}$, $P_0=\E P$. By
Lemma~\ref{poincare} we have $\|P'\|\le w$. Using
$a\E Z=-\rho P_0$ and $\re(\rho/a)\le\gamma/\ell$ in
\eqref{q} and then using \eqref{split}, we get
\begin{align*}
 tE&\le D(X^2+Xw+\gamma |P_0|^2/\ell),\\
 (2t-1)E&\ge DX^2+d w^2/k+2\gamma|P_0|^2 .
\end{align*}
Relative to the last quadratic form the largest eigenvalue of
$D(X^2+Xw)$ in the first two variables is
$(1+\sqrt{1+Dk/d})/2$. The quotient of the coefficients of
$|P_0|^2$ is $D/(2\ell)<1$. This gives the first inequality.
For the second use $Dk<n(n-2)<d^2$.
\end{proof}

It follows that $(n-1)/(1-t)>2(n+\sqrt n)$ with a uniform
strict margin for each fixed $n$, since $Dk\le n(n-2)$.
This proves Theorem~\ref{numeric} in dimensions $n\ge36$.
For $n=3$ we obtain $t>0.85$ by substituting $0.85$ in
$(2t-1)^2(1+Dk/d)\ge1$ and using monotonicity.
For $n=4,5$ we shall use $t>0.72$.

\subsection{The mixed term}
We now use the boundary conditions $G\cdot\nu=0$ and
$B\nu=P\nu$ together. Put
\[
 \Gc=\Gamma(G),\qquad \HH=\|M_0\|^2+\Gc,\qquad
 \sigma=\|B_s\|^2 .
\]
The term $\HH$ occurs in both curvature estimates.
We keep the pairing of $M_0$ with $B_0$ until we combine them. Set
\[
 m_0=\frac1d\|\tr M\|^2=\frac{b}{d}(p+y+2q),\qquad
 L_0=\|B_0\|^2=D e-x-g-y/d .
\]

\begin{lemma}\label{mixed}
Define the real expressions
\begin{align}
 \Kc={}&(D-2t\ell+2z)e+(2\ell-1)x+(n+1-\ell^2-z)y
       \nonumber\\
     &+\big(2t(\ell-1)-2z-n-1\big)g+(b+2\gamma)p-m_0,
            \label{defK}\\
 \Yc={}&2g+(\ell-1)C_0+z C_1-N_0-D e+x-y
                  +\frac{\gamma(q+y)-z e}{d}.\label{defY}
\end{align}
Then
\begin{align}
          \Kc&=\Gc+\|M_0\|^2+2\|B_s\|^2,\label{K}\\
          \Yc&=\re\ip{M_0}{B_0}-2\|B_s\|^2.\label{Y}
\end{align}
\end{lemma}
\begin{proof}
Compute $I=\re\ip{\gs G}B$ in two ways. The boundary term
vanishes because $G\cdot B\nu=P G\cdot\nu=0$, with conjugation
on $B$ in the complex pairing. Thus
\[
 I=-\re\ip G{\dv_S B}
   =g+(\ell-1)C_0+z C_1-N_0 .
\]
On the other hand \eqref{grad} gives
\[
 I=\|B\|^2-2\|B_s\|^2+\re\ip M B+y,\qquad
 \re\ip M B=\re\ip{M_0}{B_0}
                      +\frac{\re(\rho(Q-y))}{d}.
\]
This proves \eqref{Y}. For \eqref{K}, expand the transpose
pairing using symmetry of $M-ZI$ to obtain
\[
 \re\ip{\gs G}{(\gs G)^t}
   =2 I-\|B\|^2+2\|B_s\|^2+\|M\|^2+d y
                          -2\re\ip{\tr M}Z .
\]
Consequently $\Gc+\|M_0\|^2+2\|B_s\|^2$ equals
\[
 \|a Z+\rho P\|^2-2 I+\|B\|^2-d y
             -2\re(\rho(Q-y))-(d-1)g-m_0 .
\]
Substitute \eqref{GW}--\eqref{Gh}. The mixed pressure terms
reduce to $2\re(\bar a Q)$, which is $-2\ell q+2z e$.
Collecting coefficients proves \eqref{defK}.
\end{proof}

All the surface integrations by parts here are valid for $H^1$
fields on the Lipschitz section. In particular only first
derivatives of $A$ and $P$ are used. Keeping the last term of
\eqref{Y} with its sign is essential. For example
$\Kc+\Yc$ cancels the skew part completely.

\section{The estimate for the degree}\label{certificate}
We combine the radial identity \eqref{split} and the mixed
identity of Lemma~\ref{mixed}. We first use the two traces
of the remaining part of the Hessian to estimate the angular
gradient of the pressure.

\subsection{The two contractions of the Hessian}
For the part $J$ of $H$ with all three indices tangential,
the Stokes equation and the divergence equation prescribe two
different contractions. We have
\begin{equation}\label{contractions}
   \sum_b J_{abb}=(H_P+\rho W)_a,\qquad
   \sum_a J_{aab}=\rho G_b.
\end{equation}
The first identity is the tangential part of the trace of $H$.
The second follows by differentiating $\dv u=0$ in direction $e_b$,
since the omitted term is $\omega\cdot H(\omega,e_b)=-\rho G_b$.

Put
\[
 \alpha=\frac{d+1}{(d-1)(d+2)},\qquad
 \beta=\frac2{(d-1)(d+2)},\qquad \delta=d\beta .
\]
For a tensor symmetric in the last two slots with contractions
$R_1,R_2$ as in \eqref{contractions}, we have
\begin{equation}\label{minimum}
 \|J\|^2\ge\alpha\|R_1\|^2+\delta\|R_2\|^2
                         -2\beta\re\ip{R_1}{R_2}.
\end{equation}
Indeed the adjoints of the two contractions are $v_a\delta_{bc}$
and $(v_b\delta_{ac}+v_c\delta_{ab})/2$ in indices $a,b,c$.
Their Gram matrix is
$\left(\begin{smallmatrix}d&1\\1&(d+1)/2\end{smallmatrix}\right)$.
The inverse gives exactly \eqref{minimum} by orthogonal projection.

The radial slots in $H$ give $b(2E-x)$ and the remaining slots
give $\|M\|^2+\|J\|^2$. Since $\|\nabla\pi\|^2=bp+h$,
\eqref{split} implies
\begin{align}
 F_* &:=[k(2t-1)-2b]D e-(kD-b)x-(2k\gamma+b)p
            \nonumber\\
     &\ge m_0+\HH+\|J\|^2+h .\label{F}
\end{align}
Put
\begin{align}
 J_0={}&F_*-m_0-\alpha b v-\delta b g+
                 2\beta(bC_0+\gamma N_0+z N_1).
                 \label{defJ}
\end{align}
It follows from \eqref{minimum} and \eqref{F} that
\begin{equation}\label{radres}
 \mathcal R:=J_0-(1+\alpha)h
     -2\alpha\re\ip{\rho W}{H_P}-\HH\ge0 .
\end{equation}
In particular the coefficient of $\ip W{H_P}$ involves $\rho$,
which need not be real.

\subsection{Combining the two identities}
In \eqref{radres} we can eliminate both $h$ and the pairing
of $W$ with $H_P$ by completing one square. We allow a complex
multiple of $G$ in this square. This will give a term involving
$N_1$ in \eqref{coeff}, whose sign is favourable for controlling
nonreal degrees.

\begin{prop}\label{cert}
Let $\Delta,C\ge0$, $s,L,c\in\R$ and suppose
\begin{equation}\label{admit}
                2(1-\Delta)+\Delta(4s-s^2)\le0 .
\end{equation}
Put $r_*=1+\alpha$, $\Lambda=L-\tfrac32 i\tau$ and
\begin{align}
 \Jc={}&J_0+r_*\big(2\re(\Lambda\ip G{H_P})+|\Lambda|^2g\big)
        +2\alpha\re(\Lambda\bar\rho\ip G W)
        +\frac{\alpha^2 b}{r_*}v .\label{J}
\end{align}
Then
\begin{equation}\label{certificateA}
 \mathcal A=\Jc+(\Delta-1)\Kc+
              \Delta(2s\Yc+s^2 L_0)+C\|P'+cZ'\|^2\ge0 .
\end{equation}
\end{prop}
\begin{proof}
By \eqref{radres} we have
\[
  \Jc-\HH=\mathcal R+
   r_*\left\|H_P+\Lambda G+\frac{\alpha\rho}{r_*}W\right\|^2\ge0.
\]
To use the mixed term, add
\[
  \Delta\left(\|M_0+s\sym B_0\|^2+\Gamma(G)\right)
                               +C\|P'+cZ'\|^2 .
\]
Now $\|\sym B_0\|^2=L_0-\sigma$ and
$\re\ip{M_0}{B_0}=\Yc+2\sigma$. Since $\HH=\Kc-2\sigma$,
the sum is
\[
 \mathcal A+\big[2(1-\Delta)+\Delta(4s-s^2)\big]\sigma .
\]
This proves \eqref{certificateA}.
\end{proof}

Observe that the coefficient of $i\tau$ in $\Lambda$ is the
same in every dimension. The terms in \eqref{J} involving
$\Lambda$ are given by
\begin{equation}\label{reparts}
 \begin{aligned}
 \re(\Lambda\ip G{H_P})&=L N_0+\tfrac32 zN_1,\\
 \re(\Lambda\bar\rho\ip G W)
    &=L(\gamma C_0-zC_1)+\tfrac32 z(C_0+\gamma C_1).
 \end{aligned}
\end{equation}
In particular we do not need a separate choice of parameters
for large imaginary parts.

\subsection{Exclusion of a closed strip}
\begin{proof}[Conclusion of the proof of Theorem~\ref{numeric}]
Let $3\le n\le35$, and denote the right hand side of
\eqref{targets} by $b_n$. If the asserted strict inequality
fails then \eqref{box} and Lemma~\ref{large} imply
\begin{equation}\label{rectangle}
 t_0\le t\le 1-\frac{n-1}{b_n},\quad
 0\le z\le\frac{n-2}{2},\qquad
 t_0=\begin{cases}
 0.85& n=3,\\
 0.72& n=4,5,\\
 0.5& 6\le n\le35 .
 \end{cases}
\end{equation}
For fixed $t,z$, \eqref{certificateA} is linear in
$(e,x,y,g,p_0,p_1)$. Indeed, to expand the scalar products use
\begin{equation}\label{expand}
 \|Z'\|^2=y-bp_0,\qquad
 \ip{P'}{Z'}=-q+(\gamma\ell-z)p_0+i\tau(e+np_0).
\end{equation}
Here $e>0$, $p_0,p_1\ge0$, $0\le y\le x\le t e$ and
$0\le g\le De-x-y/d$ by $L_0\ge0$. Thus it suffices to check
strict negativity at the following eight vectors
\begin{equation}\label{vertices}
 \begin{gathered}
 (1,x,y,g,0,0),\qquad
 (x,y)\in\{(0,0),(t,0),(t,t)\},\quad g=0\text{ or }D-x-y/d,\\
 (0,0,0,0,1,0),\qquad (0,0,0,0,0,1).
 \end{gathered}
\end{equation}
The first six are obtained by taking the top and bottom of the
interval for $g$ over the three vertices of a triangle. The
last two allow arbitrary nonnegative pressure norms.

After each substitution the expression is polynomial in $t,z$
of degrees at most six and two, respectively. In particular
the odd powers of $\tau$ cancel on taking real parts. With
the parameters in Appendix~\ref{app}, all its Bernstein
coefficients on \eqref{rectangle} are strictly negative.
This contradicts \eqref{certificateA}. Since there are only
finitely many strict inequalities and the coefficients depend
continuously on the right endpoint, the rectangle can be
enlarged slightly in $t$. This proves the assertion about the
infimum as well.
\end{proof}

\section{How many balls have a given transverse dimension?}

We return to a fixed bounded convex domain in $\R^n$ and prove
sufficiency in Theorem~\ref{criterion}. Write $d=n-1$ and fix
$2<p<P_\Omega$.
To leave room for the real variable argument we choose
\[
          p<p_1<q<P_\Omega,\qquad 0<\delta<q/p_1-1 .
\]
All estimates below are local on a convex graph $x_n=\varphi(x')$
with slope bounded by $L$. Put $D_R(Q)=B_R(Q)\cap\Omega$ and
\[
 I_Q(u,R)=\inf_a\left(R^{-n}\int_{D_R(Q)}|u-a|^2\right)^{1/2},
 \qquad e_Q(R)=R^{-1}I_Q(u,R).
\]
In this section and the next we write
$W=(|\nabla u|^2+|\pi|^2)^{1/2}$. We work with zero traction on an enlarged patch. The
local estimate (11.1) of \cite{V} gives for a fixed $\theta>0$
\begin{equation}\label{velocity}
 \left(R^{-n}\int_{D_{\theta R}(Q)} W^2\right)^{1/2}
                        \lesssim e_Q(R).
\end{equation}
In particular the pressure here is the full pressure. Subtracting
a constant from it would change the traction.

\subsection{Translation directions and cone decay}
Say that a cone has at least $l$ translation directions if it
is invariant by translation along an $l$-dimensional vector
space. For $0\le l\le d$ let $a(l)$ be the infimum of $1$
and the real parts in $(0,1)$ of degrees on cones in
$\mathcal C(\Omega)$ with at least $l$ translation directions.
Choose $0<\beta_l<a(l)$ so that
\begin{equation}\label{beta}
 q(1-\beta_l)<d-l\quad(0\le l<d),\qquad
 q(1-\beta_d)<\delta/2 .
\end{equation}
This is possible by \eqref{individual}, since $q<P_\Omega$ and
$j(C)-1\le d-l$ on this family. For $l=d$ the only
possibility is a half-space and $a(d)=1$.

\begin{lemma}\label{fixed}
Fix $C\in\mathcal C(\Omega)$ with at least $l$ translation
directions. There are $\alpha>\beta_l$ and $C_1$ depending on
the cone such that every local energy solution on $C\cap B_R$
with zero traction on the wall in $B_R$ satisfies
\[
 I_0(u,r)\le C_1(r/R)^\alpha I_0(u,R),\qquad 0<r<R .
\]
\end{lemma}
\begin{proof}
Split off the largest space of translations. After an orthogonal
change of coordinates the cone is a product $C_j\times\R^{n-j}$
with $C_j$ pointed, $j\le n-l$. This follows by taking the
lineality space of the closed cone, namely the intersection with
its negative. If $j=1$ the result follows from flat regularity.

Consider a mode with $0<t<1$. Every derivative along the invariant
factor is another solution with zero traction, by translation of
tests. By \cite[Lemma 9.2]{V} its velocity and pressure belong to the
local energy class, so if nonzero with nonconstant velocity its
degree $\lambda-1$ is strictly above the energy line $\re z=-(n-2)/2$.
This contradicts \cite[Theorem 9.1]{V}. A constant derivative is
impossible by homogeneity, and a pressure alone is zero. Thus both
fields are independent of these variables. In dimension $j$ the
transverse components solve the Stokes problem and the axial
components are scalar harmonic functions with zero normal
derivative. These assertions follow by using product tests and
integrating in the axial variables. The scalar modes would require
$\lambda(\lambda+j-2)$ to be a Neumann eigenvalue on the link,
impossible by Lemma~\ref{poincare} (on an arc use its length $\le\pi$).
In dimension two even the transverse mode is excluded by local
square integrability of its second derivatives, which would
require $2t-2>0$. We have shown that all subunit modes
with $t>0$ arise from the pointed factor in dimension $j\ge3$.
Conversely such modes extend by independence of the other
variables and by adding zero velocity components. The energy
and the weak boundary condition follow by integration in the
axial variables.

By \cite[Theorem 9.1]{V} and the definition of $a(l)$,
the strip up to any $\alpha\in(\beta_l,a(l))$ is free of poles above
the energy line apart from translations at zero.

For clarity, we use the fixed cone inversion of
\cite[Proposition 11.1]{V}. On the energy line the velocity block
is the Riesz map in the angular norm
$\|\gs U\|^2+((n-2)^2/4+|\Im\lambda|^2)\|U\|^2$ and the divergence
has a uniform right inverse. The compact perturbation argument
and the large frequency estimate there apply on the enlarged
finite strip. Cut off radially after subtracting the best
constant. The differentiated cutoff produces data supported in
an annulus controlled by \eqref{velocity}. Shifting the Mellin
line to $\alpha$ only subtracts a constant velocity, by
\cite[Theorem 9.1]{V}, which excludes a logarithmic companion. At $R=1$ the
resulting bound is
$\int_{D_c(0)}|X|^{-n-2\alpha}|u-a|^2\lesssim I_0(u,1)^2$
for some $a$ and $c>0$. This gives the assertion.
\end{proof}

\subsection{A uniform estimate at a prescribed scale}
Write $Q=(x,\varphi(x))$. We measure distance to cones by
the uniform distance on $|y|\le1$ from
\[
             \varphi_{x,R}(y)=
            \frac{\varphi(x+Ry)-\varphi(x)}R
\]
to convex homogeneous functions of slope at most $L$ whose
epigraphs have at least $l$ translation directions. Denote the
distance by $d_l(x,R)$. The comparison family is compact by
uniform convergence on the disk and compactness of the spaces
of directions. In graph coordinates the directions are the
lifts of linear subspaces of the base, with linear vertical
component of norm at most $L$.

In a compactly contained subchart there are $R_0>0$, $\eta>0$
and $J<\infty$ such that $0<R\le R_0$ and $d_l(x,R)\le\eta$
implies
\[
 I_Q(u,2^{-i}R)\le 2^{-i\beta_l}I_Q(u,R)
                 \quad\text{for some }1\le i\le J.
\]
Indeed, otherwise choose radii tending to zero, with errors
tending to zero and failure eventually at every fixed step.
Dilate each radius to one and normalise $I=1$ after subtracting
the mean. The limiting graph agrees on the unit disk with a
cone having at least $l$ translation directions. This cone
belongs to $\mathcal C(\Omega)$. To see this, one may take
a further dilation by factors tending to infinity so slowly
that the errors multiplied by these factors still tend to zero.
The rescaled comparison cones are unchanged and the disks of
comparison now exhaust the base. This explains why conical
agreement on a single disk suffices.

By \eqref{velocity} we may reflect the
velocities in the graphs on a smaller ball with uniform $H^1$
bounds and extend the pressures by zero with bounded $L^2$
norms. Weak convergence against fixed ambient tests and strong
$L^2$ convergence of the velocities give a solution on the
limiting cone, with convergence of the oscillations on small
fixed balls. Lemma~\ref{fixed} contradicts the failures for
large fixed $i$. We may take the same $J,\eta$ for all $l$.

Choose a large dyadic number $B>2^J$. If $d_l(x,R)\le\eta/B$,
the same comparison cone works with error at most $\eta$ at
all radii between $R/B$ and $R$. Iterate the preceding steps
until the next step would cross $R/B$, and use inclusion for
the last factor of at most $2^J$. Thus
\begin{equation}\label{step}
         e_Q(R/B)\le C B^{1-\beta_l}e_Q(R)
\end{equation}
with $C$ independent of $B$. Without any comparison the factor
$B^{1+n/2}$ always suffices.

\subsection{Counting the centres}
After scaling a sufficiently small patch, take centres in $B'_1$ with a sufficiently large
surrounding chart and radii $R_i=B^{-i}$, $i\ge0$. Fix small
positive thresholds $\eta_l\le\eta/B$, starting with $\eta_d$
and choosing them successively smaller down to $\eta_0$. Give
$(x,R)$ the largest label $l$ for which $d_l(x,R)\le\eta_l$.
If there is none, call the scale exceptional at $x$.

\begin{lemma}\label{count}
The thresholds may be chosen so that the following hold.
\begin{enumerate}
\item Each $x$ has at most $M=M(B,L,n,\eta_0)$ exceptional scales.
\item In a base ball of radius $R/10$ the centres with label
$l$ at radius $R$ can be covered by at most $C_d B^l$ balls
of radius $R/(10B)$. For the exceptional centres we use $C_d B^d$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion the functions
$f_r(\xi)=(\varphi(x+r\xi)-\varphi(x))/r$, $|\xi|=1$, increase
with $r$ and are bounded by $L$ in modulus. If $d_0(x,R)>\eta_0$,
some increment $f_R-f_{aR}$ must exceed a fixed $c>0$ for a
fixed $0<a<1$. Otherwise take $a\downarrow0$ with the largest
increment tending to zero. A uniform limit of the rescaled
graphs on the unit disk is homogeneous on every ray by
monotonicity. Its homogeneous extension is convex of slope at
most $L$, by dilating any two points into the disk. This is a
contradiction. A fixed finite net of directions detects an
increment of at least $c/2$. Sum the increments in each direction,
using bounded overlap of $[aR_i,R_i]$ in logarithmic scale.

For the second assertion only $l<d$ needs proof. Fix $B$ and
$\eta_{l+1}$. With $\eta_l$ sufficiently small all the indicated
centres lie within $R/B$ of an affine $l$-plane in the base.
Otherwise, scaling to $R=1$ and letting $\eta_l$ tend to zero,
choose $l+2$ points, each after the first at distance at least
$1/B$ from the affine span of the preceding ones. In the limit
they remain affinely independent. The limiting graph is conical
on the unit disk about each of these centres $x_i$. These
disks share a neighbourhood of $x_0$ since their centres were
in a ball of radius $1/10$. Subtracting the Euler identities
there gives a.e.
\[
 \nabla\varphi(y)\cdot(x_i-x_0)=\varphi(x_i)-\varphi(x_0).
\]
For the cone about $x_0$ the identities extend by homogeneity
to the whole base. Integration along lines, or convolution,
shows that it has at least $l+1$ translation directions.
Uniform convergence on the full unit disk about the first
centre contradicts $d_{l+1}>\eta_{l+1}$ there. Covering the
indicated tube proves the bound, with constant independent of
the thresholds and $B$.
\end{proof}

Let $I_*=I_{Q_0}(u,C_0)$, where $Q_0$ is above zero and $C_0$
is a fixed large radius containing the initial balls. We claim
\begin{equation}\label{moment}
          \int_{B'_1} e_Q(R_h)^q\,dx\le C_B B^{\delta h} I_*^q .
\end{equation}
Indeed, fix a sequence of labels at the first $h$ scales.
Starting with a fixed cover by balls of radius $1/10$, use
Lemma~\ref{count} in each successive ball. The measure of this
set of centres is at most
$C_d^{h+1}\prod_{i<h} B^{l_i-d}$, assigning $l_i=d$ at exceptional
steps. Multiply by the $q$-th power of the estimates
\eqref{step} and use $e_Q(1)\lesssim I_*$. At the at most $M$
exceptional steps use the inclusion bound, absorbing their
total cost in $C_B$. At every other step
$l_i-d+q(1-\beta_{l_i})\le\delta/2$ by \eqref{beta}. There are
at most $(d+2)^h$ sequences. The remaining factors exponential
in $h$ are independent of $B$ and are absorbed by $B^{\delta h/2}$
by choosing $B$ large \emph{before} choosing the thresholds.
This proves \eqref{moment}.

\section{From the integral estimate to boundary data}
\subsection{Stopping at the tangent plane}
The small loss $B^{\delta h}$ in \eqref{moment} is harmless
if we stop the iteration when the graph is well approximated
by its tangent plane. The following gives the details for
the traction condition.

Write $\mu=\Delta\varphi$ and $K(x)=\sup_{0<r<4}\mu(B'_r(x))/r^d$.
By \cite[Lemma 8.1]{V},
\begin{equation}\label{curv}
 |\{x\in B'_1:K(x)>t\}|\lesssim 1/t,\qquad
 \Lip_{B'_s(x)}(\varphi-\nabla\varphi(x)\cdot y)
                                  \lesssim K(x)s,\quad s\le1
\end{equation}
at almost every centre. Here the Lipschitz seminorm acts on $y$.
This uses positivity of the Hessian measure, two Poincar\'e
inequalities and convexity to pass from the mean error to a
bound on slopes on the smaller ball.

\begin{lemma}\label{stop}
For some $c>0$ depending only on the dimension and slope bound,
\[
 r\le c/(1+K(x))\quad\Longrightarrow\quad
                    \sup_{0<s\le r}e_Q(s)\lesssim e_Q(r).
\]
\end{lemma}
\begin{proof}
First work at scale one about zero. Let the graph have slope
within $\eta$ in $L^\infty$ of a fixed plane of outward normal
$\nu_0$ through zero. Suppose $I_0(v,1)\le1$ and the traction
has norm at most $\eta$ in $L^\infty$. There are fixed
$0<\tau<1/4$, $C_2$, and then $\eta>0$ such that there is a
matrix $M$ and a number $b$ with
\begin{equation}\label{flat}
 \tr M=0,\quad (M-bI)\nu_0=0,\quad |M|+|b|\le C_2,\qquad
                 I_0(v-MX,\tau)\le\tau^{3/2}.
\end{equation}
Indeed, \eqref{velocity} on a unit patch holds with an additional
$C\|g\|_\infty$ on the right. To see this, on nested graph boxes
of comparable fixed size, lift the divergence with zero trace on
the artificial boundary as in \cite[(11.1)]{V}. Testing with the
lift of the pressure gives $\|\pi\|_2\lesssim\|\nabla v\|_2+
\|g\|_\infty$ by the trace inequality. In the energy test
$\chi^2(v-a)$ the extra boundary pairing is bounded by an
arbitrarily small multiple of the larger gradient integral
plus $C_\epsilon(\|g\|_\infty^2+(t-s)^{-2}\|v-a\|_2^2)$
on boxes with gap $t-s$. This follows from the trace inequality
on $\chi(v-a)$ and Young's inequality. Iterating gives the claim.
Thus as $\eta\to0$ we have the same compactness as in the
proof of \eqref{step}. The limit is a flat homogeneous traction
solution. Its first Taylor polynomial and pressure at the centre
satisfy the first three conditions and give error $C\tau^2$
by flat boundary regularity. Choose $\tau$ so that this is
less than $\tau^{3/2}/2$. Rotation of the limiting matrix to
the approximating plane preserves the constraints. Strong
convergence in $L^2$ gives \eqref{flat} by contradiction.

Rescale the ball of radius $r$ in the lemma to unit size and
normalise $I_0(u,1)=1$, the zero case being immediate. By
\eqref{curv} the slope error at size $\rho$ is at most $C c\rho$.
Starting with $(M_0,b_0)=(0,0)$ construct affine approximations
with the first two conditions in \eqref{flat} and
\[
 I_0(u-M_i X,\rho_i)\le\rho_i^{3/2},\qquad \rho_i=\tau^i .
\]
Apply \eqref{flat} to
$\rho_i^{-3/2}(u(\rho_i X)-\rho_i M_i X)$, modulo constants,
with pressure $\rho_i^{-1/2}(\pi(\rho_i X)-b_i)$.
Its traction is bounded by $C c \rho_i^{1/2}(|M_i|+|b_i|)$,
since $(M_i-b_iI)\nu_0=0$. Add $\rho_i^{1/2}(M,b)$ to the
current coefficients. The sum of the increments is bounded
by $C_2/(1-\sqrt\tau)$, so choosing $c$ small at the outset
justifies every step. This bounds $e_0(\rho_i)$ uniformly.
Inclusion fills the intermediate scales.
\end{proof}

Let $h(x)$ be the first integer $h\ge0$ with $R_h\le c/(1+K(x))$.
By \eqref{curv}, $|\{h(x)\ge i\}|\le C_B B^{-i}$. By the
lemma and inclusion at intermediate scales, followed by
H\"older and \eqref{moment},
\begin{align}
 \int_{B'_1}\sup_{0<s\le1}e_Q(s)^{p_1}\,dx
 &\lesssim_B\sum_{i\ge0}\int_{\{h(x)\ge i\}} e_Q(R_i)^{p_1}\,dx
 \nonumber\\
 &\lesssim_B I_*^{p_1}
       \sum_{i\ge0}B^{-i(1-p_1/q-\delta p_1/q)}
 \lesssim_B I_*^{p_1} .\label{maximal}
\end{align}
The series converges by our choice of $\delta<q/p_1-1$.

\subsection{Conclusion of the positive direction}
At a point $X$ in a fixed aperture cone from $Q$ and close to
$Q$, the interior estimate for the biharmonic derivatives of
$u$ and harmonic pressure, followed by \eqref{velocity} with
$R$ a sufficiently large multiple of $|X-Q|$, gives
$W(X)\lesssim e_Q(R)$. In particular \eqref{maximal} controls
the local vertical supremum. The normalisation $I_*$ is bounded
by the volume root mean square of $W$ on a fixed enlarged ball
by Poincar\'e, and this in turn by the boundary root mean
square of a maximal function there by vertical integration.

We explain the aperture used to localise the global argument.
Put $\N W(Y)=\sup_X(1+|X-Y|/\dist(X,\partial\Omega))^{-4n-1}W(X)$.
It has equivalent $L^a$ norm to $NW$ for $1<a<\infty$ by
change of aperture. For the part of the supremum close to a
surface ball of radius $r$, average $W$ over the interior ball
of radius $\dist(X,\partial\Omega)/2$. The horizontal maximal
function of the local vertical supremum controls this average
with a loss of $(1+|X-Y|/\dist(X,\partial\Omega))^d$, absorbed
by the weight. In the remaining part, $|X-Y|+\dist(X,\partial
\Omega)\gtrsim r$, weights are comparable throughout the surface
ball. Thus rescaling \eqref{maximal} gives, for some fixed $K_0$,
\begin{equation}\label{rh}
 \left(\av_{\Delta_r}(\N W)^{p_1}\right)^{1/p_1}
        \lesssim\left(\av_{\Delta_{K_0r}}(\N W)^2\right)^{1/2}
\end{equation}
whenever the traction vanishes on the enlarged patch.

On the fixed convex domain start with the $(N)_2$ solution.
Split the datum with a cutoff on a large dilation of the surface
ball and correct the integral by a bump of mass one in the
intervening annulus. Both parts have integral zero. Use the
global $L^2$ estimate for the near part and \eqref{rh} for
the far part. The triangle inequality and the same $L^2$ estimate
bound the enlarged average for the far part by the
root mean squares of the original maximal function and the datum.
Lemma 2.1 of \cite{V} now gives the estimate at $p<p_1$ as in
Section 14.2 of that paper. Indeed $L^p\subset L^2$ on the bounded boundary
for $p>2$, so the $(N)_2$ solution exists and the estimate
puts it in the required class. Any second solution would
also belong to the class of uniqueness at $p=2$. For $1<p\le2$
we use \cite[Theorem C and Section 12]{V}.

\section{Necessity and the endpoint}\label{necessity}
We shall derive a local estimate for a solution with zero
traction from solvability on $\Omega$. This avoids prescribing
the traction of a mode on the spherical cap of a truncated cone.
The integrability of this datum near the intersection of the cap
with the wall is part of the difficulty.

\begin{lemma}\label{localtrace}
Assume $(N)_p$ holds on $\Omega$, $p>2$, and write
$\Omega_i=(\Omega-Q_i)/r_i$ for a sequence converging to
$C\in\mathcal C(\Omega)$. If $(u,\pi)$ is a local energy solution
in $\Omega_i\cap B_2$ with zero traction on the boundary patch,
then for all large $i$
\begin{equation}\label{uniformtrace}
 \|\nabla_{\mathrm{tan}} u\|_{L^p(\partial\Omega_i\cap B_{1/8})}
 \lesssim \|u\|_{H^1(\Omega_i\cap B_2)}
              +\|\pi\|_{L^2(\Omega_i\cap B_2)}
\end{equation}
with a constant independent of $i$.
\end{lemma}
\begin{proof}
The Neumann estimate at $p$ and the Dirichlet estimate at
$p'=p/(p-1)$ are invariant under these dilations and translations.
We work on $\Omega_i$.
Write $\Lambda$
for the Neumann to Dirichlet map at $p=2$, normalised
by zero boundary mean. For mean zero $f\in L^p$,
$\|\nabla_{\mathrm{tan}}\Lambda f\|_p\lesssim\|f\|_p$ by translation
of graphs and uniqueness for $(N)_2$. The operator $\Lambda$ is
self-adjoint on mean zero data by the energy identity. Put
$D_{ab}=\nu_a\partial_b-\nu_b\partial_a$. It is skew under
surface integration, by the divergence theorem. See also
\cite[(12.1)--(12.2)]{V}. Thus for
Lipschitz vector fields $h$ supported on the boundary in $B_{1/8}$,
\[
 \left|\int f\cdot\Lambda(D_{ab}h)\right|
 =\left|\int h\cdot D_{ab}\Lambda f\right|
 \lesssim\|f\|_p\|h\|_{p'} .
\]
The integrals are on $\partial\Omega_i$. All pairings can be taken
over the reals and applied to both parts of the mode.
We may subtract the boundary mean from an arbitrary $L^p$ test
with a loss of at most a factor two, since $\Lambda(D_{ab}h)$
has mean zero. Consequently the normalised solution $(v,\rho)$ with traction
$D_{ab}h$ satisfies
\[
             \|Nv\|_{p'}\lesssim\|\Lambda(D_{ab}h)\|_{p'}
                              \lesssim\|h\|_{p'} .
\]
Here we used the convex Dirichlet estimate of \cite[Theorem B]{V}.
Indeed the $(N)_2$ solution belongs to the $(D)_2$ class
by integration along verticals and hence to the $(D)_{p'}$
class. The velocity trace has zero flux by the divergence equation.

We claim that on the part of $1/3<|X|<1/2$ in $\Omega_i$
\[
       \|v\|_2+\|\nabla v\|_2+\|\rho\|_2\lesssim\|h\|_{p'} .
\]
Indeed $\|v\|_{L^1(\Omega_i\cap B_1)}\lesssim\|Nv\|_{p'}$
by integration on verticals in the rescaled chart with a fixed
aperture. On larger annuli without boundary data, the local
supremum estimate of \cite[Proposition 11.2]{V} and the interior
estimate bound the supremum on a smaller annulus by $C b^{-n/2}$
times the $L^2$ norm on a larger one with gap $b$. Interpolate
between $L^1$ and the supremum and iterate on halving gaps,
choosing the coefficient of the larger supremum less than
$2^{-n-1}$. This gives the asserted bound for $v$.
Use \eqref{velocity} in balls touching the wall. Farther
inside we use the interior gradient and pressure oscillation
estimates. To recover the full pressure, join the interior
balls to a wall ball by finitely many overlapping balls in
$1/5<|X|<4/5$. Such a cover works for all large $i$.
Indeed the compact part at a fixed positive distance from the
wall is joined to a point of the wall ball by paths in the open
annulus on the limiting cone. A finite subcover of the paths and
starting balls suffices by local graph convergence.

Take a radial cutoff $\chi$ equal to one on $B_{1/3}$ and zero
outside $B_{1/2}$. Test the two equations with $\chi v$ and
$\chi u$ and subtract. With $S_v=\nabla v-\rho I$ this gives
\[
 \left|\int_{\partial\Omega_i}u\cdot D_{ab}h\right|
  =\left|\int_{\Omega_i} (S_v^t u-S^t v)\cdot\nabla\chi\right|
  \lesssim
   (\|u\|_{H^1}+\|\pi\|_2)\|h\|_{p'}.
\]
Here the norms on the right are on $\Omega_i\cap B_2$.
Duality bounds every $D_{ab}u$ in $L^p$ on the smaller patch.
In graph coordinates the operators with one index vertical
give the coordinate derivatives of the trace multiplied by
the vertical component of the unit normal, up to sign. This
proves \eqref{uniformtrace}.
\end{proof}

\subsection{Passage to a limiting cone}
Let $(u,\pi)$ be a mode of $C$ of degree $\lambda$ in the
open strip and set $j=j(C)$. We approximate this solution
on $C\cap B_4$ by local solutions on $\Omega_i\cap B_4$.
The closures of these convex sets converge in Hausdorff
distance and have a common interior ball. Use the radial
maps $\Phi_i$ of Section~\ref{radialpart} from the first
truncation onto the others. Transport the functional
\[
  \mathcal F(V)=\int_{C\cap B_4}S:\nabla V,\qquad
  \mathcal F_i(V)=\mathcal F(V\circ\Phi_i).
\]
It annihilates constants and $\mathcal F_i$ vanishes for
tests supported in $B_2$ for all large $i$. Solve on the
truncated domains with right hand side $\mathcal F_i$, zero
divergence and zero velocity mean, using all $H^1$ tests.
The energy estimates are uniform by Poincar\'e and the
divergence lift on John domains \cite{ADM}, adding a multiple
of the position vector for the mean. The John constants are
uniform by convexity and the common inner and outer balls.
After pullback, the solutions converge weakly along a subsequence
in $H^1\times L^2$ to the given mode modulo a translation. Indeed
one can use the pullbacks of fixed tests in the weak identity,
since the maps and their differentials converge as in
Section~\ref{radialpart}. Uniqueness follows by testing the
difference with itself and then using the divergence lift.

On a smaller graph disk the velocity traces converge strongly
in $L^2$ along a subsequence by flattening and compactness of
the trace. The interior limit agrees with that obtained by the
radial maps. This follows by strong $L^2$ compactness, first
comparing the two changes of variables on continuous functions
and then using their uniform Jacobian bounds. By
Lemma~\ref{localtrace}, the coordinate derivatives of the graph
traces are bounded in $L^p$. Passing to the weak limit gives the
same integrability for the trace of the mode.

Split off the translation directions as in Lemma~\ref{fixed}
and write $t=\re\lambda$. The angular trace of the velocity on the transverse wall
cannot vanish identically. Otherwise extend both fields by
zero across an open wall patch. The trace and variational
traction conditions give a weak Stokes solution across the
patch, contrary to interior analyticity and nontriviality.
The radial direction in the transverse variables is tangent
to the wall. The $p$-integral of that derivative on a product
patch, if $p\ge(j-1)/(1-t)$, dominates a positive multiple of
\[
                    \int_0^c r^{j-2-p(1-t)}\,dr=\infty .
\]
For complex modes use the sum of the estimates for the real
and imaginary parts. We have proved the strict inequality $p<(j-1)/(1-t)$
for every mode entering \eqref{individual}.

\subsection{Attainment}
We check attainment when $P_\Omega<\infty$. Take a minimising
sequence of cones and modes and pass to a subsequence within
one chart, with $j(C_i)=j$ fixed. The cone graphs have a common
slope bound, so they converge along a subsequence. Their limit
$C$ belongs to $\mathcal C(\Omega)$ by a diagonal choice of
the original rescalings approximating $C_i$ on larger and larger
balls. Passing to a limit of the invariant subspaces gives
$j(C)\le j$. We have
$t_i\to t=1-(j-1)/P_\Omega<1$, bounded away from zero by
Lemma~\ref{large}. Also the imaginary parts are bounded by
\eqref{box}. Normalise the volume $L^2$
norm of each velocity on the unit ball to one. Homogeneity and
\eqref{velocity} give compactness on fixed balls, exactly as in
the proof of \eqref{step}. The limit is a nonzero homogeneous
solution with degree of real part $t$. Its quotient in
\eqref{individual} is no larger than $P_\Omega$, proving
attainment. The common slope bound here is specific to a fixed
domain and is unavailable for \eqref{critical}.

This proves the remaining implication in Theorem~\ref{criterion},
including failure at a finite endpoint.

\begin{proof}[Proof of Corollary~\ref{universal} and Theorem~\ref{main}]
By Lemma~\ref{fixed} every mode in \eqref{individual} reduces
to a mode on a pointed cone in dimension $j(C)\ge3$. Thus
$P_\Omega\ge P(n)$. Conversely for any finite $p>P(n)$
there are a pointed cone $C_j$ and a degree with quotient
less than $p$. Take
$\Omega=(C_j\times\R^{n-j})\cap B_1$. Its tangent cone at zero
carries the extended mode, so Theorem~\ref{criterion} gives
failure on this domain. The divergence of $2(j+\sqrt j)$
as $j\to\infty$ proves the assertion about the minimum.
Theorem~\ref{numeric} now gives Theorem~\ref{main}. In
particular, among the explicit estimates \eqref{targets}, it
is dimension five which gives the common bound.
\end{proof}

\subsection{Which limits need moving centres?}
For a boundary point $Q$ denote by $\mathcal V_Q$ the linear
span of all supporting normals there. We claim that if
$Q_i\to Q$ and the limit cone is $C$, then
\begin{equation}\label{span}
        j(C)\le\dim\mathcal V_Q .
\end{equation}
Moreover, a pointed limit $C$ must be the actual tangent cone
at $Q$.

To prove this, use the graph $\varphi$ near $Q$, let $x_i\to x$
be the base points and let $\psi$ be the homogeneous limit of
$\varphi_{x_i,r_i}$. Its subdifferential $K=\partial\psi(0)$
is contained in $\partial\varphi(x)$. Indeed for fixed small $y$
and $0<r_i<1$, convexity gives
\[
  \varphi(x_i+y)-\varphi(x_i)
       \ge\frac{\varphi(x_i+r_i y)-\varphi(x_i)}{r_i}
              \longrightarrow \psi(y).
\]
The graph cone of $\psi$ has $d-\dim\operatorname{aff}K$
translation directions, since $\psi$ is the support function
of $K$ and such directions in the base annihilate $K-K$.
This proves \eqref{span} by lifting supporting slopes to
normals $(v,-1)$.

If $C$ is pointed, choose $v$ and $b>0$ with $B_b(v)\subset K$.
Then $\varphi(z)-v\cdot z$ has its unique minimum at $x$
in the chart. For every fixed $\rho>0$, the rescaled function
$\varphi_{x_i,r_i}(y)-v\cdot y$ is at least $b\rho/2$ on
$|y|=\rho$ for large $i$, and is zero at the centre.
Convexity puts the minimiser inside that ball. Hence
$|x_i-x|=o(r_i)$ and the limit is the tangent at $x$.

\begin{cor}\label{edges}
If $\dim\mathcal V_Q\le2$ at every boundary point of a bounded
convex domain in any dimension, we have
$(N)_p$ for every $1<p<\infty$. In particular this covers
intersections of two smooth convex bodies with nonempty
common interior. In dimension three only the usual pointed
tangent cones at individual boundary points need be tested
in \eqref{individual}.
\end{cor}
\begin{proof}
Cones with $j(C)\le2$ contribute no subunit modes by
Lemma~\ref{fixed}. For an intersection as stated, the normal
cone is generated by the active normals, by convexity and the
common interior point. In dimension three any remaining
limit must be pointed and hence is an actual tangent cone.
\end{proof}

\section{A scalar condition giving every finite exponent}\label{cap}
Sometimes one can check the criterion in Theorem~\ref{criterion}
using only the first positive Neumann eigenvalue of the scalar
Laplacian on a spherical section. For this purpose it is important
to subtract the mean of the velocity in the energy identity and
to keep its contribution in the radial estimate.

\begin{prop}\label{narrow}
Let $C$ be a convex cone in $\R^n$, $n\ge3$, and let $\mu$ be the
first positive scalar Neumann eigenvalue on $\Sigma$. If
\begin{equation}\label{narrowtest}
                 \mu\ge n-1+\sqrt{n(n^2-n-1)},
\end{equation}
then $C$ has no degree with $0<\re\lambda<1$.
\end{prop}
\begin{proof}
Suppose such a mode exists. Return to the notation of
Section~\ref{radialpart}. Testing with constant vectors times
a radial cutoff gives
\[
             b_0:=\E(P\omega)=\lambda\E U .
\]
Write $u_1=\|U'\|$, $e_0=\E\omega$ and
$\sigma_0^2=1-|e_0|^2$. By Poincar\'e applied to the coordinate
functions, $\sigma_0^2\le d/\mu$. We claim that
\begin{equation}\label{projectmean}
 \|P\omega-b_0\|\le
           \frac{\sqrt h+\sqrt d\,|b_0|}{\sqrt{\mu-d}} .
\end{equation}
Indeed,
$|e_0||\E P|\le |b_0|+\sigma_0\|P'\|$ by Cauchy's inequality.
Squaring and using
$\|P\omega-b_0\|^2=\|P'\|^2+|\E P|^2-|b_0|^2$
gives $|e_0|\|P\omega-b_0\|\le\|P'\|+\sigma_0|b_0|$.
This proves \eqref{projectmean}.

Now $x=|\lambda|^2u_1^2+|b_0|^2$. Put $s=2t-1$.
By \eqref{split} and Cauchy's inequality,
\begin{align*}
 h+kD|b_0|^2&\le k(sE-D|\lambda|^2u_1^2),\\
 (\sqrt h+\sqrt d\,|b_0|)^2
    &\le(k+d/D)(sE-D|\lambda|^2u_1^2).
\end{align*}
Since $\E(\lambda U-P\omega)=0$, the last factor in the
pairing $\ip{\lambda U-P\omega}U$ in \eqref{q} can be replaced
by $U'$. Using \eqref{projectmean} and putting $a_0=D u_1^2/E$
we obtain
\begin{equation}\label{capestimate}
 1\le t a_0+
   \sqrt{\frac{(Dk+d)a_0(s-|\lambda|^2a_0)}{\mu-d}} .
\end{equation}
The angular energy gives $\mu u_1^2\le\|\gs U\|^2=E-x$.
Consequently
\[
  0<a_0\le\frac{D}{\mu+|\lambda|^2}
       \le\frac{n}{\mu+1}<1.
\]
For the middle inequality use $D=n-2(1-t)$ and
$2(\mu+1)\ge n(1+t)$. Also
$s-|\lambda|^2a_0\le1-a_0$. Rearranging \eqref{capestimate}
and squaring gives
\[
 \mu-d\le(Dk+d)\frac{a_0}{1-a_0}
       <(n(n-2)+d)\frac{n}{\mu-d},
\]
contrary to \eqref{narrowtest}.
\end{proof}

\begin{cor}\label{full}
Suppose that for every $C\in\mathcal C(\Omega)$ with $j(C)\ge3$,
the pointed factor satisfies \eqref{narrowtest} with $n=j(C)$.
Then $(N)_p$ is solvable for every $1<p<\infty$.
In particular this holds on a rectangular box in $\R^3$.
\end{cor}
\begin{proof}
The first assertion follows from Lemma~\ref{fixed} and
Theorem~\ref{criterion}. In dimension three it suffices to
check the pointed tangent cones by Corollary~\ref{edges}.
For the octant, even reflection in the three coordinate planes
gives a spherical eigenfunction even in each coordinate.
The first nonconstant degree is two, realised by
$\omega_1^2-\omega_2^2$. Hence $\mu=6>2+\sqrt{15}$.
\end{proof}

The same argument in dimension three applies whenever every
pointed tangent has $\mu\ge2+\sqrt{15}$. No agreement with a
cone in a neighbourhood of a vertex is required. In every
dimension \eqref{narrowtest} holds on spherical caps of
sufficiently small radius $a$, since rescaling geodesic normal
coordinates to the unit ball gives $\mu\gtrsim_n a^{-2}$.

\section{How far can these estimates go?}\label{limit}
It is natural to ask if a more careful choice of the parameters
in Proposition~\ref{cert} will give all finite $p$. We first
show that even adding a further estimate obtained from a scalar
Neumann problem leaves a limitation to this procedure.

\subsection{A scalar Neumann test}
In Lemma~\ref{mixed} we used $G$ itself in the integration
by parts. One can obtain a further inequality by testing
against gradients with prescribed divergence. We return to
the notation of Sections~\ref{radialpart}--\ref{certificate}.

Put
\[
 \kappa=1+c_0\rho,\qquad \chi=\rho a,\qquad
 F=\kappa P'+\frac{\rho}{d}Z',\qquad T=dF-\chi R .
\]
\begin{lemma}\label{polar}
For every $H^1$ tangent field $V$ on $\Sigma$ with $V\cdot\nu=0$ on $\sph$,
\begin{equation}\label{weak}
 \boxed{\quad \ip{M_0}{D_0 V}+\Gamma(G,V)
               =\ip{\gs F-\chi G}{V} .\quad}
\end{equation}
\end{lemma}
\begin{proof}
Transpose the identity for $\gs G$ in \eqref{grad} and use the symmetry of $M$.
Integration by parts in $B$ gives no boundary term since
$B\nu=P\nu$ and $V\cdot\nu=0$. Hence
\begin{align*}
 \ip M{\gs V}+\Gamma(G,V)
 &=\ip{\dv_S G+Z}{\dv_S V}-(d-1)\ip G V+\ip{\dv_S B}V\\
 &=\ip{(1+\rho)H_P-\rho aG}V .
\end{align*}
Here $(a-1)\lambda-d=-\rho a$. Subtracting the trace adds
$\ip{\gs(\tr M)/d}V$ on the right, which proves \eqref{weak}.
\end{proof}

\begin{prop}\label{lift}
For every mean zero $\psi\in H^1(\Sigma)$,
\begin{equation}\label{lifted}
 (d-1)\HH\ge d\|F\|^2-|\chi|^2g+2\re\ip T\psi
                         -\big(\|\gs\psi\|^2-d\|\psi\|^2\big).
\end{equation}
\end{prop}
\begin{proof}
Let $f$ be of mean zero in $L^2(\Sigma)$ and take $w$ as in
Lemma~\ref{poincare}. Use \eqref{weak} with $V=\gs w$. Expanding
$\|M_0-D_0V\|^2+\Gamma(G-V)\ge0$ and using \eqref{norm} gives
\[
 \HH\ge 2\re\ip F f-c_0\|f\|^2+
      \frac{\|(d-1)\gs w-\chi G\|^2-|\chi|^2g}{d-1}.
\]
The square is bounded from below by
$2\re\ip{(d-1)\gs w-\chi G}{\gs\psi}-\|\gs\psi\|^2$.
The two pairings are given by
$\ip{\gs w}{\gs\psi}=\ip f\psi$ and
$\ip G{\gs\psi}=\ip R\psi$. Choose $f=(F+\psi)/c_0$ and
expand the square to get \eqref{lifted}.
\end{proof}

To see where this improves the estimate, let $\mu_i>0$ denote
the positive scalar Neumann eigenvalues on $\Sigma$ and $T_i$
the corresponding Fourier coefficients. Taking finite sums
for $\psi$ in \eqref{lifted} and optimising the coefficients gives
\begin{equation}\label{spectral}
 (d-1)\HH\ge d\|F\|^2-|\chi|^2g+
             \sum_{\mu_i>d}\frac{|T_i|^2}{\mu_i-d},
 \qquad T_i=0\quad\text{if }\mu_i=d .
\end{equation}
We consider $\psi=mP'+lZ'$ for arbitrary real $m,l$.
This allows us to retain a mixed term involving $\gs P$ and
$W$ which also occurs in \eqref{radres}. To write the resulting
inequality as a quadratic form put
\[
  B_*=d\|F\|^2-|\chi|^2g,\qquad
  h_Z=\|\gs Z\|^2=(t^2+z)g+2tC_0-2zC_1+v .
\]
In computing the coefficients one can use
$T=(d\kappa-\rho\chi)P'+(\rho-a\chi)Z'$.

\subsection{The scalar inequalities}
Take $\lambda=t$ real and normalise $e=1$.
We now regard the eight numbers
\[
          x,\ y,\ g,\ p_0,\ p_1,\ h,\ \sigma,\ w=\re\ip W{H_P}
\]
as independent real variables. Define $\HH=\Kc-2\sigma$, $Y_*=\Yc+2\sigma$,
$u_*=\re\ip{P'}{Z'}$, $y_*=\|Z'\|^2$ by \eqref{expand}, and
$T_P=\re\ip T P$, $T_Z=\re\ip T Z$. The scalar formulae above determine all entries of the matrices
\begin{equation}\label{grams}
 \begin{gathered}
 \begin{pmatrix}\HH&Y_*\\Y_*&L_0-\sigma\end{pmatrix},\qquad
 \begin{pmatrix}p_1&u_*\\u_*&y_*\end{pmatrix},\qquad
 \begin{pmatrix}
 g&C_0&N_0\\ C_0&v&w\\ N_0&w&h
 \end{pmatrix},\\[3pt]
 \begin{pmatrix}
 (d-1)\HH-B_*&T_P&T_Z\\
 T_P&h-dp_1&tN_0+w-du_*\\
 T_Z&tN_0+w-du_*&h_Z-dy_*
 \end{pmatrix}.
 \end{gathered}
\end{equation}
All four matrices are positive semidefinite for modes.
For the first one use $\Gamma(G)\ge0$. The last is precisely
\eqref{lifted} for all $\psi=mP'+lZ'$, by homogeneity of the
quadratic form. The other two are Gram matrices. This gives
a convenient way to search for the multipliers. For fixed $t$
the entries and the remainder $\mathcal R$ are affine in the
eight unknowns. One can first look for a separating linear
combination at $z=0$, then check the resulting inequality
on the entire rectangle of complex degrees.

\begin{prop}\label{obstruction}
At each pair in the following table there are rational values
of the eight unknowns for which $0<y<x<t$, $p_0,p_1,\sigma>0$,
$\mathcal R>0$ and all four matrices in \eqref{grams}
are positive definite.
\[
 \begin{array}{c|rrrr}
 n &3&4&5&6\\ \hline
 (n-1)/(1-t)&113.43614&84.38481&82.30172&85.95
 \end{array}
\]
Consequently even allowing the parameters in
Proposition~\ref{cert} to depend on the degree cannot exclude
these values using just the indicated inequalities.
\end{prop}
\begin{proof}
The rational values are given in Appendix~\ref{app}. Substitute
in \eqref{radres} and check the leading principal minors in
\eqref{grams}. The proof of Proposition~\ref{cert} uses only
nonnegative quadratic forms in these matrices, $\mathcal R$
and the scalar sign conditions. This proves the last assertion.
\end{proof}

In particular the best common upper bound obtainable from
this collection of scalar inequalities lies between $82.30171$
and $82.30172$. These data give no upper bound for $p_*$.
They prescribe a few integrals on the link and give neither
a link nor a solution of the system.

\subsection{Allowing all scalar Neumann tests}
There is a further point concerning Proposition~\ref{lift}.
Replacing the two tests $P',Z'$ by arbitrary spectral sums
in \eqref{lifted} still leaves the same obstruction if we
use only $\mu_i\ge d$ about the scalar spectrum. We give
the details to distinguish this from a statement about the
spectrum of an actual section.

In each column of the last table in Appendix~\ref{app} replace
$\sigma$ by zero and $h$ by
\begin{equation}\label{hstar}
         h_*=\frac{vN_0^2+gw^2-2C_0N_0w}{gv-C_0^2}.
\end{equation}
This is the value for which the determinant of the third
matrix in \eqref{grams} is zero. We have $0<h_*<h$ and the
other three matrices remain positive definite, by the same
rational check. The remainder in \eqref{radres} is still
positive. Indeed in changing $\sigma$ one must also increase
$\HH$ by $2\sigma$ in that formula, and we include this
change in the check.

Let $P',Z'$ be a basis of a real two dimensional Hilbert
space with Gram matrix given by the second matrix in
\eqref{grams}. Define the self-adjoint operator $A_*$ by
prescribing the matrix of its form in this basis to be
\[
             \begin{pmatrix}h_*&tN_0+w\\ tN_0+w&h_Z\end{pmatrix}.
\]
The lower right block of the fourth matrix gives $A_*>dI$.
Take $A_*^{1/2}$ as the formal gradient and put
\[
     G=A_*^{-1/2}R,\qquad
     W=A_*^{1/2}Z'-tG,\qquad R=aZ'+\rho P'.
\]
Then $\ip G{A_*^{1/2}P'}=N_0$ and
$\ip G{A_*^{1/2}Z'}=tg+C_0$. Moreover $\|G\|^2=g$.
Indeed changing the vectors in the third matrix from
$(G,W,H_P)$ to $(G,H_P,tG+W)$ preserves its zero determinant.
Taking the Schur complement of the last two rows and columns
gives exactly $\ip{A_*^{-1}R}R=g$. This recovers all entries
of that matrix. Every mean zero test in this model lies in
the span of $P',Z'$. Thus the last matrix in \eqref{grams}
gives \eqref{lifted} for every such test, equivalently the
optimised estimate \eqref{spectral}. Additional orthogonal
eigenvectors with eigenvalues greater than $d$ and zero
components of $P',Z'$ do not change the estimate.

\subsection{The pressure and the skew part of the gradient}
There is further information in the equation and the coupled
boundary conditions. We give one formulation of what would
suffice for the full range. Recall that $\xi=a-2$ and put
\[
  \Phi=\re\ip G{H_P}+\re(1/\xi)h
       =\gamma p-\ell q+ze+\re(1/\xi)h.
\]
Use $\|H\|^2\ge bE$ and $\|\nabla\pi\|^2=bp+h$ in \eqref{split}
and eliminate $q$. We obtain
\begin{align}
 -\frac D\ell\Phi\ \ge\
 &\left(\gamma+\frac b k-\frac z\ell\right)E
   +\left(\frac b k+\gamma(2-D/\ell)\right)p\nonumber\\
 &+\left(\frac1k-\frac D\ell\re(1/\xi)\right)h>0 .
 \label{necessary}
\end{align}
All three coefficients are positive since $0<k<\re\xi$
and $D<\ell$. In particular a proof that $\Phi\ge0$ on the
remaining strip would imply $p_*=\infty$.

On the other hand
\[
 \dv_S(B^t-B)=\xi(W-G)-H_P .
\]
Indeed $\dv_S B^t=-(a-1)G-W$ by the second contraction in
\eqref{contractions}. Use \eqref{div} for $\dv_S B$.
This already excludes the modified data in \eqref{hstar}
for an actual solution. Indeed $\sigma=0$ would imply
$H_P=\xi(W-G)$, whereas the four columns give
$h_*\ne \xi^2(v+g-2C_0)$. For $\sigma>0$ the divergence
of the skew part enters. Testing against a scalar gradient gives
\begin{equation}\label{boundary}
 \Phi=\re\ip W{H_P}
      +2\re\left(\frac1{\xi|\Sigma|}\int_{\sph}
                  B_s\nu\cdot\nabla_{\sph}\bar P\right).
\end{equation}
For a smooth test the contraction with its Hessian vanishes.
Thus on a rough section the integral divided by $|\Sigma|$
is defined by the continuous functional
$\ip{\dv_S B_s}{\gs P}$. Here $\dv_S W=-aZ$ follows by tracing
$\gs W=\lambda B-ZI$. Thus integration by parts in $W$
gives a boundary term involving $W\cdot\nu=\lambda U\cdot\nu$.
The other boundary term involves $-2B_s\nu=(B^t-P I)\nu$.
An estimate for their sum would use both components of the
wall condition.

One can also improve the scalar estimate for $\|P'+cZ'\|^2$
on an individual section. Harmonicity of the pressure and
$\dv_S W=-aZ$ give
\[
 \Delta_S P=\rho\xi P,\qquad
 \Delta_S Z=-(1+\lambda)a Z-\lambda\rho P .
\]
Set $L_\lambda=\Delta_S-\rho\xi$ and
$Z_h=2(n-2+2\lambda)Z+\lambda\rho P$. Then $L_\lambda P=0$
and $L_\lambda Z=-Z_h$. For every real $c$ we have
\begin{equation}\label{projection}
 \|P'+cZ'\|^2\ \ge\
 c^2\!\!\sup_{\substack{\varphi\in C^\infty_c(\Sigma),\
                    \E\varphi=0\\ L_\lambda^*\varphi\ne0}}
        \frac{|\ip{Z_h}{\varphi}|^2}{\|L_\lambda^*\varphi\|^2}.
\end{equation}
Indeed, pair with $L_\lambda^*\varphi$ and integrate by parts.
The supremum vanishes only if $Z_h$ is constant, in which
case $\Delta_S Z_h=-(1+\lambda)a Z_h$ gives $Z_h=0$.
This separates the two equations even when the scalar
Cauchy inequality for $P'$ and $Z'$ is close to equality.
A lower bound uniform under degeneration of the section, or
an estimate using the full wall condition in \eqref{boundary},
would give additional information beyond \eqref{grams}.

\appendix
\section{The finite calculation}\label{app}

We give all the parameters in order to make the numerical part
of the proof reproducible. Every terminating decimal in the tables
is an exact rational number. The accompanying file
\texttt{check\_stokes\_neumann\_hexagon.py} uses only the Python
standard library. Its input consists of the numbers printed here.

\subsection{The polynomial check}
For each row check \eqref{admit}. In \eqref{rectangle} change
variables affinely to $(u,v)\in[0,1]^2$. At each vector in
\eqref{vertices} evaluate $\mathcal A$ at $(i/6,j/2)$,
$0\le i\le6$, $0\le j\le2$, to obtain a matrix $E$. Define
\[
  (M_k)_{ij}=\binom kj (i/k)^j(1-i/k)^{k-j},
              \qquad 0\le i,j\le k ,
\]
where $0^0=1$. Then the coefficient matrix in the product
Bernstein basis of degrees six and two is
\[
                     M_6^{-1} E (M_2^{-1})^t .
\]
This follows by evaluation of the basis functions on the grid.
The matrices are invertible by polynomial interpolation.
The largest of the $33\cdot8\cdot7\cdot3=5544$ entries over
all tests is less than $-2\cdot10^{-9}$. The basis functions
are nonnegative with sum one, which proves the strict
negativity used in Section~\ref{certificate}. This checks
the whole rectangle, including its boundary.

\subsection{The five parameters}
Use the following table in Proposition~\ref{cert}, with $b_n$
as in \eqref{targets}. In particular the last square in
\eqref{certificateA} can be omitted for $n\ge8$.
\begin{center}
\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{crrrrr}
\toprule
$n$&$L$&$\Delta$&$s$&$c$&$C$\\
\midrule
3&0.165678461617&1.363306325679&0.132366636988&0.106704238275&0.017446181725\\
4&0.386390978236&1.804605577094&0.221415193498&0.268477045417&0.070389466196\\
5&0.612042339048&2.256240058010&0.276673949011&0.434091374156&0.144913184968\\
6&0.83852168&2.71061785&0.31375045&0.59919939&0.23224409\\
7&1.09015&3.13153&0.33885&0.76145&0.12085\\
8--9&1.492&3.98&0.3732&0&0\\
10--13&2.24&5.36&0.406&0&0\\
14--18&3.27&5.71&0.405&0&0\\
19--35&4.32&5&0.419&0&0\\
\bottomrule
\end{tabular}
\end{center}

\Needspace{14\baselineskip}
\subsection{The formal data in Proposition~\ref{obstruction}}
Here $e=1$, $z=0$, $t$ is given by the table in the
proposition and the variables are listed in columns.
\begin{center}
\scriptsize\setlength{\tabcolsep}{3pt}
\begin{tabular}{crrrr}
\toprule
&$n=3$&$n=4$&$n=5$&$n=6$\\
\midrule
$x$&0.9451306220103241&0.892285333229868&0.85736140654798&0.833829770936213\\
$y$&0.3489865806052462&0.268787445382169&0.216629381748709&0.180221500519056\\
$g$&0.6516599319341967&0.729168618559938&0.751417155279013&0.756437632657332\\
$p_0$&0.0000000029469701&0.000000015352398&0.000000024247416&0.000020550640061\\
$p_1$&0.0039734820556309&0.019374169689407&0.040820613470592&0.064708121639329\\
$h$&0.0189231453974607&0.111751876549088&0.286116606470016&0.537976271857781\\
$\sigma$&0.0000000002779392&0.000000001526927&0.00000000178571&0.000000004297986\\
$w$&-0.0707725893165537&-0.14535006099141&-0.222913049476045&-0.301972263540677\\
\bottomrule
\end{tabular}
\end{center}

\end{document}